\documentclass[11pt]{article}
\usepackage[a4paper,margin=29mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[hidelinks]{hyperref}
\usepackage{microtype}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}\newtheorem{remark}[theorem]{Remark}
\DeclareMathOperator{\Li}{Li}

\newcommand{\R}{\mathbb R}

\newcommand{\Pp}{\mathbb P}

\newcommand{\D}{\Delta}
\newcommand{\A}{\mathcal A}
\newcommand{\J}{\mathcal J}
\newcommand{\I}{\mathcal I}
\newcommand{\eps}{\varepsilon}

\allowdisplaybreaks[2]
\title{Coprime Extremal Sums: Zero-Free Regions, Hall Transport, and Prime-Gap Moments}
\author{pengcheng chen}
\date{December 4, 2026 --- revised manuscript}
\begin{document}
\maketitle
\begin{abstract}
Let $G(N)$ be the maximum sum of a pairwise coprime subset of $\{1,\dots,N\}$ and let $\Delta(N)=1+\sum_{p\le N}p+N\pi(\sqrt N)-G(N)$. We give three related results on the first question of Erd\H{o}s Problem 879. First, the existence of a uniform fixed power saving below $N^{3/2}$ is equivalent to the existence of a fixed-width zero-free strip for the Riemann zeta function. The equivalence also holds for fixed positive power weights and for the existence of a power saving in any fixed positive moment. We give a quantitative upper bound in terms of the asymptotic rightmost zero boundary. Second, on the Riemann hypothesis, $\Delta(N)\ll N^{9/8}(\log N)^C$ uniformly, while its dyadic mean is $O(X(\log X)^C)$ on $X<N\le2X$; consequently $\Delta(N)=N^{1+o(1)}$ on a single set of natural density one. Third, an independent-row relaxation has deficit exponent exactly $(1+\kappa)/2$, where $\kappa$ is the exponent of the square moment of prime gaps. The proofs use one-sided Hall transport, an adaptive disjoint-interval energy bound, and a converse zero-detection argument based on approximate convexity and high-order logarithmic derivatives. On RH the actual deficit is $N$ times a critical queue congestion area, up to $O(N(\log N)^C)$. No finite factorization computation is required. These results do not establish the uniform near-linear bound, nor do they establish that this bound is equivalent to RH.
\end{abstract}

\section{Definitions and preliminary accounting}
Let $N\ge2$ be an integer, $x=\sqrt N$, and let an admissible set be a subset of $\{1,\ldots,N\}$ whose distinct elements are pairwise coprime. For fixed $\nu>0$ put
\[
 G_\nu(N)=\max_S\sum_{a\in S}a^\nu,\qquad
 B_\nu(N)=1+\sum_{p\le N}p^\nu+N^\nu\pi(x),\qquad
 \D_\nu(N)=B_\nu(N)-G_\nu(N).
\]
Primes are denoted by $p,q$; all logarithms are natural. The unweighted problem is Erd\H{o}s's problem on the maximal sum of a pairwise coprime set \cite{erdos,bloom}. Throughout this paper the benchmark is exactly $B_\nu$ above. All asymptotic statements concern sufficiently large $N$ (or the indicated real scale). We use $\pi(t)=\#\{p\le t\}$ and $\pi_{<}(t)=\#\{p<t\}$. The exponent $C$ in a logarithmic loss is a fixed constant, which may increase from one estimate to the next; any dependence of implicit constants on fixed parameters is indicated where relevant.

\subsection*{Principal conclusions}
Write $\Delta=\Delta_1$, and let $\rho$ range over the nontrivial zeros of $\zeta$, counted with multiplicity. Define
\[
 \alpha_\nu=\limsup_{N\to\infty}\frac{\log(1+\Delta_\nu(N))}{\log N},\qquad
 \Theta=\sup_\rho\Re\rho,\qquad
 \Theta_\infty=\limsup_{|\Im\rho|\to\infty}\Re\rho.
\]
The following are the main results; the indicated theorems contain their proofs.
\begin{itemize}
\item \textbf{Uniform bound on RH:} $\Delta(N)\ll N^{9/8}(\log N)^C$ (Theorem~\ref{thm:hall}). More precisely, $\Delta(N)=N\mathcal J(\sqrt N)+O(N(\log N)^C)$, with $\mathcal J$ the critical queue area (Theorem~\ref{thm:queue}).
\item \textbf{Density-one bound on RH:} $X^{-1}\sum_{X<N\le2X}\Delta(N)\ll X(\log X)^C$. In particular a single set of natural density one satisfies $\Delta(N)=N^{1+o(1)}$ (Theorem~\ref{thm:mean} and Corollary~\ref{cor:density}). This is not a uniform near-linear estimate.
\item \textbf{Zero-free-strip equivalence:} $\alpha_\nu<\nu+1/2$ if and only if $\Theta<1$, for every fixed $\nu>0$. Moreover $\alpha_1\le3(1+\Theta_\infty)/4$ and $3/2-\alpha_1\asymp1-\Theta_\infty$ (Theorem~\ref{thm:main}). The equivalence is with a fixed-width zero-free strip, not with RH.
\item \textbf{Prime-gap correspondence:} the relaxed independent-row exponent satisfies $\alpha_{\mathrm{ind}}=(1+\kappa)/2$ unconditionally (Theorem~\ref{thm:gap}). Thus the independent-row component and the genuine capacity congestion can be distinguished.
\end{itemize}
For comparison with the historical formulation on p.~120 of \cite{erdos}, write $G_{<}(N)$ for the unweighted maximum with $a_i<N$. The displayed historical benchmark there is $H(N)=\sum_{p\le N}p+N\pi(\sqrt N)$. Removing the possible element $N$ from an optimal set gives
\[
 0\le G_1(N)-G_{<}(N)\le N,\qquad
 H(N)-G_{<}(N)=\Delta(N)+G_1(N)-G_{<}(N)-1.
\]
If instead the endpoint prime is excluded from the benchmark, the additional change is at most $N$. Thus the historical deficits differ from the present one by $O(N)$: the upper bounds at or above the linear exponent and the existence of a fixed power saving below $N^{3/2}$ are unaffected. We use the present nonnegative deficit throughout, in particular for finite identities and real positive moments.

Every optimal set contains $1$ and each prime not dividing any selected composite. Write $\mathcal C$ for the set of selected composites, $k(a)$ for the number of distinct prime divisors of $a$ at most $x$, and $U$ for the number of small primes not dividing a composite. Every composite has $k(a)\ge1$, and at most one prime divisor above $x$, necessarily of exponent one. Hence, with $m=\pi(x)-|\mathcal C|$,
\begin{equation}\label{eq:account}
 m=U+\sum_{a\in\mathcal C}(k(a)-1),\quad
 \D_\nu=N^\nu m+\sum_{a\in\mathcal C}(N^\nu-a^\nu)+\sum_{a\in\mathcal C}\sum_{p\mid a}p^\nu.
\end{equation}
The number of small primes that are unused by composites or occur in composites with at least two small prime factors is at most $2m$. Call these primes exceptional. In particular $\D_\nu\ge\sum_{p\le x}p^\nu$, by charging unused small primes against the first term of \eqref{eq:account}. The benchmark also gives $\D_\nu\le N^\nu\pi(x)$, by taking all primes and $1$. Neither identity requires a structural theorem about optimal factorizations.

\section{One-sided transport on a line}\label{sec:transport}
Consider a finite multiset of demand positions $z_i\in[0,Y]$ and a finite multiset of supply positions $s_j\in(0,Y]$. Each supply can serve at most one demand, and a match is permitted only if $s_j\le z_i$. An unmatched demand is assigned to a virtual supply at $0$. Let $D(u,v),S(u,v)$ count demand and supply in $(u,v]$, respectively, and put
\[
 F(v)=D(0,v)-S(0,v),\qquad M(u)=\max_{u\le v\le Y}(F(v)-F(u)),\qquad L(u)=(M(u)-S(0,u))_+.
\]
Here $w_+=\max(w,0)$. Counts define right-continuous step functions. Values at finitely many cuts are immaterial to integrals.
\begin{lemma}[Two exact costs]\label{lem:transport}
The minimum of $\sum_{\rm matched}(z-s)+\sum_{\rm unmatched}z$ equals $\int_0^Y M(u)\,du$. The minimum with unmatched cost $2z$ instead of $z$ equals $\int_0^Y(M(u)+L(u))\,du$.
\end{lemma}
\begin{proof}
Scan positions from right to left, adding demands at each position before using supplies at that position, and use each supply on the largest waiting demand. The number waiting after processing positions strictly above a cut $u$ is exactly $M(u)$: the reflected recursion for the waiting count takes a positive part after each service. Equivalently it is the maximum net excess on $(u,v]$ over all $v\ge u$.
For any matching and any such interval, its excess demands must be served at positions at most $u$ or be left unmatched. Thus at least $M(u)$ demands cross the cut. Integrating the count of crossing demands yields the first lower bound, attained simultaneously at all cuts by the scan. The additional cost for unmatched demands is the integral of the number of unmatched demands strictly above $u$. Of the at least $M(u)$ demands requiring service at or below $u$, at most $S(0,u)$ can receive such service. The largest-demand-first rule ensures that all remaining demands from above $u$ precede demands from at or below $u$ in any subsequent service. Consequently exactly $(M(u)-S(0,u))_+$ of the original demands above $u$ are unmatched. Integrating proves the second assertion. Demands at $0$ have zero cost.
\end{proof}

For the prime problem take $Y=\log(x/2)$ (we henceforth assume $x$ large), demand $z_p=\log(x/p)$ for $p\le x$, and supply $s_q=\log(q/x)$ for $x<q\le N/2$. The match condition is $pq\le N$. An unmatched $p$ uses $p^2$. Write $M_{\rm all}, L_{\rm all}$ for the full transport functions. For the critical transport, restrict both multisets to $[0,a]$, $a=\log2$, and write $M_x$ for the restricted $M$ and $\A(x)=\int_0^aM_x(u)du$. The critical model is defined for every sufficiently large real $x$ by the same demand and supply coordinates, with $N=x^2$ in the cutoffs; only when comparing with $G_\nu(N)$ is $N$ required to be an integer.
\begin{lemma}[Feasible upper bound]\label{lem:upper}
For every fixed $\nu>0$,
\[
 \D_\nu(N)\le \nu N^\nu\int_0^Y(M_{\rm all}+L_{\rm all})du+W_\nu(N),
\]
where $W_\nu(N)\ll_\nu N^{(1+\nu)/2}$ for $0<\nu<1$, $W_1(N)\ll N\log\log(3N)$, and $W_\nu(N)\ll_\nu N^\nu$ for $\nu>1$.
\end{lemma}
\begin{proof}
Construct the admissible set using $pq$ for each match, $p^2$ for unmatched demands, $1$, and all unused large primes. Its deficit is the distance loss plus the distinct prime factors consumed. The matched distance loss is $N^\nu(1-e^{-\nu(z-s)})\le\nu N^\nu(z-s)$ and the unmatched loss is $N^\nu(1-e^{-2\nu z})\le2\nu N^\nu z$. The prime-factor cost is at most $\sum_{p\le x}p^\nu+N^\nu\sum_{p\le x}p^{-\nu}$, giving the stated bounds by elementary summation and Mertens' theorem. Use Lemma \ref{lem:transport}.
\end{proof}

\section{Analytic input and adaptive interval budgets}\label{sec:analytic}
Let $1/2\le\theta<1$ be fixed, and suppose all but finitely many nontrivial zeros $\rho=\beta+i\gamma$ of $\zeta$ satisfy $\beta\le\theta$. Write $\mathcal Z_\theta=\{\rho:\Re\rho>\theta\}$ for this finite multiset. The Riemann hypothesis (RH) permits $\theta=1/2$ with no exceptions. Unless RH is explicitly imposed, the estimates in this section and the subsequent tail lemma allow these finite exceptions. Constants and logarithmic exponents may depend on $\theta$, $\mathcal Z_\theta$, and fixed block lengths. In particular, no uniformity as $\theta$ approaches $\Theta_\infty$ is assumed. Define a real smooth main term (counting zeros with multiplicity and in conjugate pairs)
\[
 P_\theta(t)=\int_2^t\frac{1-\sum_{\beta>\theta}v^{\rho-1}}{\log v}\,dv,\qquad E(t)=\pi(t)-P_\theta(t).
\]
Since every exceptional zero has $\beta<1$, writing $P(y)=P_\theta(e^y)$ gives $P'(y)\sim e^y/y$ and $P''(y)\sim e^y/y$. On bounded intervals near $t=2$ all functions involved are bounded.
\begin{lemma}[Uniform local increments]\label{lem:increment}
For $V\ge3$, a log interval $J$ of fixed bounded length with $e^y\asymp V$ on $J$, and $0<h\le1$,
\begin{equation}\label{eq:increment}
 \sup_{t\asymp V}|E(t)|\ll V^\theta(\log V)^C,
 \qquad \int_J|E(e^{y+h})-E(e^y)|^2dy\ll V^{2\theta}h(\log V)^C.
\end{equation}
The exponent $C$ denotes a fixed constant which may increase between estimates. Constants can depend on $\theta$, the finite exceptional set, and fixed interval lengths.
\end{lemma}
\begin{proof}
Set
\[
 H(t)=t-\sum_{\rho\in\mathcal Z_\theta}\frac{t^\rho}{\rho},\qquad
 R_\psi(t)=\psi(t)-H(t),\qquad \psi(t)=\sum_{n\le t}\Lambda(n).
\]
Use the truncated explicit formula \cite[Theorem 12.5]{mv} at a common height $T\asymp V$, above the exceptional ordinates, throughout the fixed enlargement of the block (including its translates by $0\le h\le1$). The endpoint error in that formula is bounded by $O(\log V)$ and the other truncation error by $O(\log^2 V)$. The passage from half weight to full weight at a prime power adds at most $O(\log V)$. The bounded elementary terms can be included in the remainder. Thus uniformly for $t\asymp V$,
\[
 R_\psi(t)=-\sum_{\substack{|\gamma|\le T\\\beta\le\theta}}\frac{t^\rho}{\rho}+O(\log^2 V).
\]
The classical unit-height zero count $\#\{\rho:j\le\gamma<j+1\}\ll\log(3+|j|)$, with multiplicities, gives $R_\psi(t)\ll V^\theta(\log V)^C$ by absolute summation. For $V^{-1}\le h\le1$, put $w=y-\log V$ and
\[
 b_\rho=V^\rho\frac{e^{h\rho}-1}{\rho}.
\]
Both the integral representation of the quotient and its endpoint bound give $|b_\rho|\ll V^\theta\min(h,(1+|\gamma|)^{-1})$. Choose a smooth nonnegative compactly supported majorant $\chi$ of the centered log block. Two integrations by parts give
\[
 \left|\int \chi(w)e^{(\beta+\beta')w}e^{i(\gamma-\gamma')w}\,dw\right|
 \ll (1+|\gamma-\gamma'|)^{-2}.
\]
The row and column sums of this absolute Gram kernel are $O(\log V)$ by the unit-height count. Schur's inequality, and splitting the coefficient sum at $|\gamma|=1/h$, yield
\[
 \sum_{|\gamma|\le T}\min(h^2,(1+|\gamma|)^{-2})\ll h(\log V)^C,
 \qquad
 \int_J|R_\psi(e^{y+h})-R_\psi(e^y)|^2dy\ll V^{2\theta}h(\log V)^C.
\]
Here $V^{2\theta}h\ge1$ absorbs the squared remainder.

Write $R_p(t)=\sum_{p\le t}\log p-H(t)$. The cumulative contribution of higher prime powers is $O(\sqrt V(\log V)^C)$ for $t\asymp V$. In an increment of log length $h$, for each exponent $j\ge2$ the possible bases lie in an interval of length $O(hV^{1/j}+1)$; summing over $j=O(\log V)$ gives an increment bound $O((h\sqrt V+1)(\log V)^C)$ for the prime powers. Its square is $O(Vh(\log V)^C)$ when $h\ge V^{-1}$. Thus the same pointwise and integrated increment bounds hold for $R_p$. Since $P_\theta'(t)=H'(t)/\log t$ (with the derivative in the variable $t$), partial summation gives for a constant $c_0$
\[
 E(t)=c_0+\frac{R_p(t)}{\log t}+\int_2^t\frac{R_p(v)}{v(\log v)^2}\,dv.
\]
This proves the pointwise bound. On subtracting the formula at $t$ and $te^h$, the terms other than $(R_p(te^h)-R_p(t))/\log(te^h)$ are $O(hV^\theta(\log V)^C)$, whose square is admissible. This proves the desired increment bound for $h\ge V^{-1}$.

For $0<h<V^{-1}$, each interval $(e^y,e^{y+h}]$ contains $O(1)$ integers, and each possible prime jump is counted on a set of centers of length at most $h$. The integral of the squared counting increment is $O(Vh)$. The smooth increment has squared size $O(V^2h^2)\ll Vh$. This finishes \eqref{eq:increment} at all scales. Replacing $\pi$ by $\pi_{<}$ changes no fixed-increment integral, since it changes the integrand only at finitely many endpoints in the block.
\end{proof}
\begin{lemma}[Disjoint interval budget]\label{lem:variation}
Let $e(y)=E(e^y)$. For any family of internally disjoint intervals $(u_j,v_j]$ in a log block as in Lemma \ref{lem:increment},
\begin{equation}\label{eq:variation}
 \sum_j |e(v_j)-e(u_j)|^2\ll V^{2\theta}(\log V)^C.
\end{equation}
The intervals need not be chosen independently of $e$.
\end{lemma}
\begin{proof}
Let $K=\lfloor\log_2 V\rfloor$ and take the nested grids with boundaries $t+2^{-k}\mathbb Z$, $0\le k\le K$, for a common translation $t\in[0,1]$. On a fixed enlargement $J'$ of the block let $\mathcal E(t)$ be the sum, over these scales and all complete grid cells in $J'$, of the squared increments of $e$. At scale $h=2^{-k}$, averaging over $t$ bounds the grid sum by
\[
 h^{-1}\int_{J''}|e(y+h)-e(y)|^2dy
 \ll V^{2\theta}(\log V)^C,
\]
where $J''$ is a fixed further enlargement. Summing over the scales, there exists a translation $t_*$ with $\mathcal E(t_*)\ll V^{2\theta}(\log V)^C$ (increasing $C$). Fix this grid before choosing any intervals.

For any internally disjoint family $(u_j,v_j]$, decompose each interval into maximal complete grid cells and at most two endpoint residual pieces of length $O(V^{-1})$. There are $O(K+1)$ complete cells per interval: at most two at each smaller scale and at most a bounded number of unit cells because the block length is bounded. The dyadic cells and residual pieces are interpreted as half-open, so distinct original intervals do not reuse complete cells or jumps. If $\mathcal C_j$ denotes the complete cells of interval $j$, Cauchy--Schwarz gives
\[
 \sum_j |e(v_j)-e(u_j)|^2
 \ll (K+1)\mathcal E(t_*)
     +\sum_{\text{residual pieces }I}|\Delta_I e|^2.
\]
Each residual piece has $O(1)$ jumps; their total number is $O(V)$ by disjointness. The sum of squared smooth increments is $\ll V^2\sum_I |I|^2\ll V$ since $\max_I |I|\ll V^{-1}$ and $\sum_I|I|=O(1)$. This bounds the residual sum by $O(V)$ and proves \eqref{eq:variation} for $\theta\ge1/2$.

For the left-continuous counting convention one can apply the proved bound and then charge endpoint differences to prime jumps: each endpoint has discrepancy at most one, and a jump location can occur at most twice as an endpoint of positive-length internally disjoint intervals. Their total squared discrepancy is $O(V)$. Reflection of the interval reverses the endpoints and preserves internal disjointness. Thus the same budget holds for the reflected strict counting convention used below. Zero-length intervals have zero increment and can be discarded.
\end{proof}

For the prime transport write $F=F^{(0)}+e_x$, where
\[
 F^{(0)}(u)=2P_\theta(x)-P_\theta(xe^{-u})-P_\theta(xe^u).
\]
In the exact formula for $F$, lower-side counting uses $\pi_{<}(xe^{-u})$, where $\pi_{<}(t)=\#\{p<t\}$, and $\pi_{<}(x)$; thus $F(u)=\pi_{<}(x)-\pi_{<}(xe^{-u})-\pi(xe^u)+\pi(x)$. This handles the demand at $z=0$ and all reflected endpoints. On the critical region, writing $B(u,v)=F^{(0)}(u)-F^{(0)}(v)$,
\begin{equation}\label{eq:drift}
 B(u,v)\asymp \frac{x}{\log x}(v-u)(u+v)\qquad(0\le u\le v\le a).
\end{equation}
This follows by integrating $P''(y)\asymp x/\log x$ on the two sides of $\log x$. Lemmas \ref{lem:increment} and \ref{lem:variation} apply to the sum of the two reflected errors, using the larger scale if they differ. For a fixed-length block at $u\ge a/2$, that larger scale is $Q=xe^u$; if the lower scale is bounded it contributes only a bounded variation. The budget for the sum follows by the squared triangle inequality applied separately to the two reflected families. Each family uses its own scale in Lemma~\ref{lem:variation}; the larger scale $Q$ dominates both resulting bounds. If the lower scale stays bounded, the counting and smooth functions have bounded total variation on the block.

\begin{lemma}[Excursions and area]\label{lem:area}
In the critical transport, let $J_j$ be the positive excursions of $M_x$, with endpoints $l_j,r_j$, lengths $\ell_j$, and heights $A_j=\sup_{u\in J_j}M_x(u)$. Then
\begin{align}
 \sum_j A_j^2&\ll x^{2\theta}(\log x)^C,\label{eq:heights}\\
 \sum_j\ell_j^2(l_j+\ell_j)^2&\ll x^{2\theta-2}(\log x)^C,\label{eq:lengths}\\
 \int_W^aM_x(u)du&\ll x^{2\theta-1}W^{-1}(\log x)^C\quad(0<W<a),\label{eq:outer}\\
 \A(x)&\ll x^{(3\theta-1)/2}(\log x)^C.\label{eq:area}
\end{align}
\end{lemma}
\begin{proof}
For a right-continuous finite step function $F$, the future maximum $H_F(u)=\max_{v\in[u,a]}F(v)$ is constant on each positive excursion of $H_F-F$: it cannot drop until a point attaining the previous maximum has been passed. More explicitly, the positive excursions are the maximal consecutive runs of elementary half-open step cells on which $M_x>0$. Each is of the form $[l_j,r_j)$, with $M_x(r_j)=0$, and $F(r_j)=H_F(u)$ for $l_j\le u<r_j$. Indeed a maximizing point for $H_F(u)$ must be a zero of $M_x$; no such point occurs before $r_j$, and monotonicity of $H_F$ forces the maximum at $r_j$. The endpoint $a$ itself has $M_x(a)=0$. This description also applies if a run begins at $0$.

Choose $u_j\in[l_j,r_j)$ at a maximal height. The intervals $(u_j,r_j]$ are internally disjoint and
\[
 e_x(r_j)-e_x(u_j)=A_j+B(u_j,r_j)\ge A_j.
\]
The variation budget gives \eqref{eq:heights}. Using instead the intervals $(l_j,r_j]$, their error increments are at least $B(l_j,r_j)\gg x\ell_j(l_j+\ell_j)/\log x$ by \eqref{eq:drift}. This proves \eqref{eq:lengths}. If $\ell_j^{\rm out}$ denotes the length of the intersection of an excursion with $[W,a]$, its full drift satisfies $B(l_j,r_j)\gg xW\ell_j^{\rm out}/\log x$ (integrate the drift derivative over that intersection). Hence
\[
 \sum_j(\ell_j^{\rm out})^2\ll x^{2\theta-2}W^{-2}(\log x)^C.
\]
Cauchy--Schwarz with \eqref{eq:heights} bounds the outer area by \eqref{eq:outer}. On $[0,W]$ the pointwise error bound and nonnegative drift give $M_x(u)\ll x^\theta(\log x)^C$. Setting $W=x^{-(1-\theta)/2}$ balances the two estimates and proves \eqref{eq:area}.

Finally, any positive witness $(u,v]$ satisfies $B(u,v)<e_x(v)-e_x(u)\ll x^\theta(\log x)^C$. Since $(v-u)(u+v)\ge(v-u)^2$, \eqref{eq:drift} shows its length is at most
\begin{equation}\label{eq:shortwitness}
 \ell=x^{-(1-\theta)/2}(\log x)^{C_1}
\end{equation}
for sufficiently large fixed $C_1$.
\end{proof}

\begin{lemma}[Noncritical tails and fallback]\label{lem:tail}
For the full transport,
\begin{align}
 \int_{a/2}^Y M_{\rm all}(u)du&\ll x^{(4\theta-2)/(1+\theta)}(\log x)^C,\label{eq:tail}\\
 \int_0^Y L_{\rm all}(u)du&\ll x^{2\theta-1}(\log x)^C.\label{eq:fallback}
\end{align}
Furthermore $M_{\rm all}=M_x$ on $[0,a/2]$ for sufficiently large $x$.
\end{lemma}
\begin{proof}
For $u\ge a/2$ write $Q=xe^u$ and $P_*=xe^{-u}=x^2/Q$. The derivative of the increasing smooth loss $-F^{(0)}$ is $P'(\log Q)-P'(\log P_*)\gg Q/\log Q$. When $P_*$ tends to infinity this follows from $P''(y)\asymp e^y/y$ on a last fixed log interval and positivity of $P''$ on the intervening large arguments; if $P_*$ stays in a fixed bounded range the upper term dominates. The bound is uniform: split at a fixed sufficiently large lower-scale cutoff. Together with \eqref{eq:drift} it implies nonnegative drift on the full range for large $x$.

Fix $d=a/4$. A witness $(u,v]$ of length at least $d$ with $v\ge a/2+d$ contains $[v-d,v]$ in the noncritical region. Its drift is $\gg xe^v/\log(xe^v)$, while its endpoint error is $O((xe^v)^\theta(\log(xe^v))^C)$. Thus it cannot be positive for large $x$. In particular a witness from $u\le a/2$ to $v\ge a$ is not positive, so the full and critical maxima agree on $[0,a/2]$. Every positive witness with $u\ge a/2$ has length less than $d$. The endpoint scales are then comparable, and integrating the derivative bound gives $v-u\ll Q^{\theta-1}(\log x)^C$.

Partition $[a/2,Y]$ into $O(\log x)$ blocks of bounded length. In each block take $Q$ at its left endpoint; all $xe^u$ in that block and its fixed enlargement are comparable to $Q$. Each positive excursion intersecting the block has a terminal maximizing point within a fixed enlargement to the right, by the preceding witness-length bound applied at a point of the intersection. For the height $H_j$ of the intersection and its length $d_j$, use respectively a highest-point witness and a witness from the left end of the intersection to the terminal point. The witnesses in each family are disjoint across excursions. Their error increments are respectively at least $H_j$ and $cQd_j/\log Q$. The reflected variation budget on the enlarged block gives
\[
 \sum_j H_j^2\ll Q^{2\theta}(\log x)^C,
 \qquad \sum_j d_j^2\ll Q^{2\theta-2}(\log x)^C.
\]
(The terminal point and endpoint conventions are as in Lemma~\ref{lem:area}.) Cauchy--Schwarz bounds the block area by $O(Q^{2\theta-1}(\log x)^C)$.

Alternatively, set $b=C'Q^{\theta-1}(\log x)^{C''}$ large enough to bound the witness lengths on the block. For each $u$ there, $M_{\rm all}(u)\le D(u,\min(u+b,Y))$. Integrating, each demand in the enlarged block contributes for at most $b$ units of $u$. There are $O(x^2/Q+1)=O(x^2/Q)$ such demands, since the demand primes are in a fixed multiplicative interval at scale $x^2/Q\ge2$. Thus the area is also $O(x^2Q^{\theta-2}(\log x)^C)$. The minimum of the two bounds is at most $x^{(4\theta-2)/(1+\theta)}(\log x)^C$, by balancing them at $Q=x^{2/(1+\theta)}$ (the first is nondecreasing and the second decreasing in $Q$). Summing over the blocks proves \eqref{eq:tail}, including $\theta=1/2$.

For $u\le a/2$, $M_{\rm all}(u)=M_x(u)\ll x^\theta(\log x)^C$. The supply count $S(0,u)=\pi(xe^u)-\pi(x)$ has smooth main increment $\gg xu/\log x$ and error $O(x^\theta(\log x)^C)$; hence it exceeds $M_{\rm all}(u)$ when $u\ge x^{\theta-1}(\log x)^{C_2}$ with a sufficiently large $C_2$. For $u\ge a/2$, the supply main increment is $\gg Q/\log Q$ and the error is $O(Q^\theta(\log x)^C)$, whereas $M_{\rm all}(u)\ll Q^\theta(\log x)^C$ by the short-witness and endpoint bounds. Thus $L_{\rm all}=0$ outside the initial interval of length $x^{\theta-1}(\log x)^{C_2}$, where $0\le L_{\rm all}\le M_{\rm all}\ll x^\theta(\log x)^C$. Integration gives \eqref{eq:fallback}.
\end{proof}

\section{Exact Hall area and the original deficit}\label{sec:exact}
\begin{theorem}[Critical Hall main term]\label{thm:hall}
Assume RH. For every fixed $\nu>0$,
\[
 \D_\nu(N)=\nu N^\nu\A(\sqrt N)+O_\nu\bigl(N^\nu(\log N)^C+N^{(\nu+1)/2}\bigr).
\]
In particular $\D_1(N)=N\A(\sqrt N)+O(N(\log N)^C)$ and $\D_1(N)\ll N^{9/8}(\log N)^C$.
\end{theorem}
\begin{proof}
Set $\theta=1/2$ in Lemmas \ref{lem:area} and \ref{lem:tail}. The full area equals $\A(x)+O((\log x)^C)$, because the two transport functions agree on $[0,a/2]$ and both tails are bounded by polylogarithms. The extra fallback area is polylogarithmic. Lemma \ref{lem:upper} gives the upper bound (the $N\log\log N$ term for $\nu=1$ is absorbed).
For the lower bound let $S$ be any optimal set, without assuming any finite factorization certificate. Each nonexceptional critical prime $p$ with $x/2\le p\le x$ is used either in $p^2$ or $pq$ with $x<q\le2x$, since both $p^3$ and $p^2q$ (when $q>x$) exceed $N$ for large $x$. Assign it its actual supply coordinate $s$ in the latter case, and $s=0$ in the former. Put $d_p=z_p-s\ge0$. Each maximal positive critical witness $(u,v]$ has length at most $\ell=x^{-1/4}(\log x)^{C_1}$ by \eqref{eq:shortwitness}. At a cut $u$ choose a maximizing endpoint $v$ with $v-u\le\ell$ if $M_x(u)>0$. Every regular demand $z_p\in(u,v]$ served by an actual supply $s>u$ uses a distinct supply in $(u,v]$ (since $s\le z_p$). All remaining demands in the witness are exceptional or regular with $s\le u<z_p$, including squares with virtual $s=0$. Consequently $M_x(u)$ is bounded by the number of such demands. A regular demand can appear in this bound only for cuts in $[s,z_p)\cap[z_p-\ell,z_p)$, of length at most $\min(d_p,\ell)$. An exceptional demand appears only for cuts in $[z_p-\ell,z_p)$, of length at most $\ell$. Integration, with the bound $2m$ on exceptional primes, yields
\[
 \A(x)\le\sum_{\text{regular critical }p}\min(d_p,\ell)+2m\ell.
\]
For $t\ge0$ the inequality $1-e^{-\nu t}\ge c_\ell\min(t,\ell)$ holds with $c_\ell=(1-e^{-\nu\ell})/\ell$. A square costs $N^\nu(1-e^{-2\nu z_p})$, at least the loss with exponent $\nu z_p$. Consequently \eqref{eq:account} gives
\[
 \D_\nu(N)\ge N^\nu\left(m+c_\ell\sum_{\text{regular critical }p}\min(d_p,\ell)\right)
 \ge N^\nu c_\ell\A(x),
\]
since $2c_\ell\ell\le1$ for sufficiently large $x$. Now $c_\ell=\nu+O_\nu(\ell)$ and $\ell\A(x)\ll(\log x)^C$ by \eqref{eq:area}. This proves the claimed lower bound. The unweighted exponent follows from $\A(x)\ll x^{1/4}(\log x)^C$.
\end{proof}
\begin{remark}
The theorem is independent of the exact optimal-factorization problem. In particular it remains valid without relying on any all-$N$ finite computation or on the assumption that a weighted optimum has the unweighted factorization structure.
\end{remark}

\section{Independent rows and the square moment of prime gaps}\label{sec:gaps}
For each small prime put $A_N(p)=\max\{p^j:j\ge1,\ p^j\le N\}$. For a feasible large prime $q>x$ with $pq\le N$ let $A_N(p,q)=\max\{p^jq:j\ge1,\ p^jq\le N\}$. Define the relaxed independent-row cost
\[
 b_p=\min\left(N-A_N(p),\ \min_{x<q\le N/p}\bigl(N-A_N(p,q)+q\bigr)\right),\qquad B_{\rm ind}=\sum_{p\le x}b_p.
\]
An empty inner minimum is $+\infty$. No matching constraint is imposed between different rows. Let $r_n$ be the increasing sequence of primes, $g_n=r_{n+1}-r_n$, and
\[
 \mathcal G(Y)=\sum_{r_n\le Y}g_n^2,\qquad
 \kappa=\limsup_{Y\to\infty}\frac{\log\mathcal G(Y)}{\log Y},\qquad
 \alpha_{\rm ind}=\limsup_{N\to\infty}\frac{\log(1+B_{\rm ind}(N))}{\log N}.
\]
The elementary bounds $1\le\kappa\le2$ follow by telescoping the gaps, using $g_n^2\ge g_n$ and Bertrand's postulate for the last gap.
\begin{lemma}[Reciprocal sampling]\label{lem:sampling}
Write $d_-(y)=y-\max\{q\le y:q\text{ prime}\}$. Then
\begin{align}
 b_p&\le 2p\,d_-(N/p)+N/p,\label{eq:row}\\
 \sum_{P\le p<2P,\ p\le x}p\,d_-(N/p)&\ll N+\frac{P^3}{N}\mathcal G(N/P).\label{eq:sampling}
\end{align}
\end{lemma}
\begin{proof}
If the largest prime $q\le N/p$ is above $x$, use $pq$. Its cost is at most $p d_-(N/p)+N/p$. Otherwise use $p^2$; since $y=N/p\ge x$ and $x-p\le y-x$, the cost is at most $p(y-p)\le2p(y-x)\le2p d_-(y)$. This proves \eqref{eq:row}.
The sampling points $N/p$ for $P\le p<2P$ are separated by at least $N/(4P^2)$. A gap of length $g$ therefore contains at most $1+4gP^2/N$ sample points. Its contribution is at most $2Pg(1+4gP^2/N)$. The gaps meeting the sample range $[N/(2P),N/P]$ have total length $O(N/P)$, including the boundary gaps by Bertrand's postulate, and their squared lengths are bounded by $\mathcal G(N/P)$ (a sample at a right endpoint contributes zero). Summing yields \eqref{eq:sampling}.
\end{proof}
\begin{theorem}[Exact exponent correspondence]\label{thm:gap}
Unconditionally,
\[
 \alpha_{\rm ind}=\frac{1+\kappa}{2}.
\]
Moreover for all sufficiently large $Y$,
\begin{equation}\label{eq:reversegap}
 \max_{Y^2/4\le N\le4Y^2/3}B_{\rm ind}(N)
 \gg \frac{Y}{\log Y}\sum_{Y\le r_n<2Y}g_n^2.
\end{equation}
\end{theorem}
\begin{proof}
From Lemma \ref{lem:sampling}, summing dyadic $P\le x$ gives
\[
 B_{\rm ind}\ll N\log N+\sum_P(P^3/N)\mathcal G(N/P),
\]
absorbing $N\sum_{p\le x}1/p$. For every sufficiently small $\eps>0$, $\mathcal G(Y)\ll_\eps Y^{\kappa+\eps}$, and the geometric sum gives $\alpha_{\rm ind}\le(1+\kappa)/2$.
For the reverse, fix primes $Y/4\le p\le Y/3$ and a gap $[r_n,r_{n+1})$ with $Y\le r_n<2Y$. For each integer $pr_n\le N<pr_{n+1}$ we have $Y^2/4\le N\le4Y^2/3$, by Bertrand's postulate ($r_{n+1}<2r_n<4Y$). For large $Y$, $p^2\le N<p^3$ and $p^2\sqrt N>N$. The pure-power option is therefore $p^2$, and any mixed option has exponent one and prime $q\le r_n$. Both have cost at least $N-pr_n$. In fact $p<\sqrt N$ in this range, so the row is present. Summing over its $pg_n$ integer values gives the explicit lower bound
\[
 \sum_{N=pr_n}^{pr_{n+1}-1} b_p(N)\ge\sum_{j=0}^{pg_n-1}j
 =\tfrac12 pg_n(pg_n-1)\gg p^2g_n^2.
\] The intervals in $N$ for different gaps at fixed $p$ are disjoint; different $p$ are separate rows, so no contribution is duplicated. The prime number theorem gives $\sum_{Y/4\le p\le Y/3}p^2\gg Y^3/\log Y$. There are $O(Y^2)$ admissible values of $N$ in the union, proving \eqref{eq:reversegap}. For any $\varepsilon>0$ the definition of $\alpha_{\rm ind}$ and \eqref{eq:reversegap} give $\sum_{Y\le r_n<2Y}g_n^2\ll_\varepsilon Y^{2\alpha_{\rm ind}-1+2\varepsilon}\log Y$. The lower bound $\sum_{Y\le r_n<2Y}g_n^2\ge\sum_{Y\le r_n<2Y}g_n\gg Y$ for large $Y$ follows from the prime number theorem (the first prime at or above $Y$ is $Y+o(Y)$ and the last gap reaches $2Y$). Thus $\alpha_{\rm ind}\ge1$ by \eqref{eq:reversegap}; the exponent in the dyadic bound is positive. Summing dyadically and taking $\varepsilon\downarrow0$ proves $\kappa\le2\alpha_{\rm ind}-1$.
\end{proof}
\begin{corollary}\label{cor:gap}
On RH, $B_{\rm ind}(N)\ll N(\log N)^3$. On the Lindel\"of hypothesis, $B_{\rm ind}(N)\ll_\eps N^{1+\eps}$. Unconditionally $B_{\rm ind}(N)\ll_\eps N^{223/200+\eps}$.
\end{corollary}
\begin{proof}
Apply \eqref{eq:sampling} to Selberg's RH bound $\mathcal G(Y)\ll Y\log^3Y$ \cite{selberg}, Yu's Lindel\"of bound $\mathcal G(Y)\ll_\eps Y^{1+\eps}$ \cite{yu}, and Stadlmann's bound $\mathcal G(Y)\ll_\eps Y^{1.23+\eps}$ \cite[Theorem 1]{stadlmann}; the first two bounds are also recorded in the introduction of \cite{stadlmann}. For the first bound $\sum_P P^2\ll N$ avoids an additional dyadic logarithm.
\end{proof}
\begin{remark}
The equality $\kappa=1$ is the exponent version of Erd\H{o}s Problem 233 \cite{bloom233}, whose stronger assertion is $\mathcal G(Y)\ll Y\log Y$. Equation \eqref{eq:reversegap} also shows that $B_{\rm ind}=O(N)$ would imply this stronger assertion. Even without any structural theorem, $B_{\rm ind}\le2\D_1$: in an optimum, the cost of each regular row is bounded by its composite loss plus its large-prime charge in \eqref{eq:account}; the at most $2m$ exceptional rows each have cost at most $N$. Thus $B_{\rm ind}\le\D_1+Nm\le2\D_1$. Consequently an affirmative answer to the first question of Problem 879 implies $\kappa=1$, hence $g_n\ll_\eps r_n^{1/2+\eps}$.
\end{remark}

\section{Exact decomposition into independent distance and congestion}\label{sec:queue}
In the critical model list the supplies $0<s_1<\cdots<s_m\le a$, and put $s_0=0$, $s_{m+1}=a$. For $0\le i<m$ let $n_i$ count demands in $[s_i,s_{i+1})$ and let $n_m$ count demands in $[s_m,a]$. Put $Q_{m+1}=0$ and $Q_i=(Q_{i+1}+n_i-1)_+$ for $i=m,m-1,\ldots,1$. Thus $Q_i$ is the backlog immediately after processing the demands and service at $s_i$. If $m=0$, use the sole interval $[0,a]$, its demand count $n_0$, and $Q_1=0$. If $s_m=a$, the last cell is a singleton and its demands are still processed by the service at $s_m$. Define
\[
 \I(x)=\sum_{p:\,z_p\in[0,a]}(z_p-\max\{s_i:s_i\le z_p\}),\qquad
 \J(x)=\sum_{i=0}^m(s_{i+1}-s_i)Q_{i+1},
\]
where the maximum uses only $0,s_1,\ldots,s_m$ (not the artificial right endpoint). Ties at a supply are assigned to its cell, and $s_m=a$ is permitted. On the interior of each nonempty cell, the waiting count is $Q_{i+1}$ plus the number of demands in that cell strictly above the cut, by the right-to-left scan in Lemma~\ref{lem:transport}. Each demand in the cell contributes $z_p-s_i$ to the integral, while the constant backlog contributes $(s_{i+1}-s_i)Q_{i+1}$. The zero-length last cell has zero integral, but its service is correctly reflected in $Q_m$. Thus exactly
\begin{equation}\label{eq:decomp}
 \A(x)=\I(x)+\J(x).
\end{equation}
Here $\I$ counts nearest-supply distance without competition, while $\J$ is the extra area due to supply capacity. This is an exact statement about the finite critical transport, not an exact identity for the original nonlinear objective.
For each $p\in[x/2,x]$ put $y=N/p$. If $q_-(y)>x$, its supply lies in the critical interval and $\log(y/q_-(y))\ll p d_-(y)/N$, since $q_-(y)\ge x$ and $y\le2x$. Otherwise the virtual supply gives distance $\log(y/x)\ll p d_-(y)/N$. Under RH, Lemma \ref{lem:sampling} and Selberg's gap estimate imply $\I(x)\ll(\log x)^3$.
\begin{theorem}[Queue main term]\label{thm:queue}
Assume RH. Then
\[
 \D_1(N)=N\J(\sqrt N)+O(N(\log N)^C).
\]
\end{theorem}
\begin{proof}
Combine Theorem \ref{thm:hall} with \eqref{eq:decomp} and the bound for $\I$.
\end{proof}

\section{Mean bounds and concentration of excursions}
\begin{theorem}[Mean deficit on RH]\label{thm:mean}
Assuming RH, $X^{-1}\sum_{X<N\le2X}\D_1(N)\ll X(\log X)^C$. In particular, for every $\eps>0$, $\D_1(N)\le N^{1+\eps}$ for a set of integers of natural density one.
\end{theorem}
\begin{proof}
Write $y=\log x$ and let $J$ be a fixed-length center interval with $e^y\asymp V$. In this proof $e(t)=E(e^t)$ uses the RH main term, and $e_{<}(t)=\pi_{<}(e^t)-P_{1/2}(e^t)$. For $0\le u\le a$, define the mirror-error increment
\[
 R_y(u,h)=e_{<}(y-u)-e_{<}(y-u-h)+e(y+u)-e(y+u+h).
\]
For fixed $u,h$ with $0<h\le1$, Lemma~\ref{lem:increment} applied on the translated or reflected log blocks gives $\int_J |R_y(u,h)|^2dy\ll Vh(\log V)^C$. We need the maximum over $h$, not just a fixed increment. For $V^{-1}\le H\le1$ put $Z_{u,H}(y)=\sup_{0\le h\le H}|R_y(u,h)|$. Subdivide $[0,H]$ dyadically to mesh comparable to $V^{-1}$. Every prefix $[0,h]$ is a disjoint union of at most one cell at each scale plus a residual of length $O(V^{-1})$. Denote by $R_{k,j}$ the corresponding mirror increment across cell $j$ of scale $k$ (it is a difference of $R_y(u,\cdot)$ values at its endpoints). Each residual is bounded by $O(1)$ because its two physical intervals contain $O(1)$ integers and the smooth increment is bounded. Cauchy--Schwarz gives, simultaneously for all prefixes,
\[
 Z_{u,H}(y)^2\ll (1+\log V)\sum_{k,j}|R_{k,j}(y)|^2+1.
\]
At scale $k$ there are $2^k$ cells of length $H2^{-k}$, so their total integrated squared increment is $O(VH(\log V)^C)$. Summing over the scales proves
\[
 \int_J Z_{u,H}(y)^2dy\ll VH(\log V)^C,
\]
uniformly in $u$. For fixed cells the strict endpoints change no integrals, and the residual bound holds for either convention.

If $H/2<h\le H$ and $u+h\le a$, \eqref{eq:drift} bounds the smooth drift below by $b=cVH(u+H)/\log V$. The positive witness contribution is at most $(Z_{u,H}(y)-b)_+\le Z_{u,H}(y)^2/(4b)$. Thus its mean is $\ll (\log V)^C/(u+H)$. Take dyadic $H$ from $1$ down to scale comparable to $V^{-1}$. Integrating in $u$ gives $\int_0^a(u+H)^{-1}du\ll\log V$; the number of scales is $O(\log V)$. Witnesses of length $O(V^{-1})$ contribute $O(1)$ by the integer count. The maximum of all nonnegative contributions is bounded by their sum. Tonelli's theorem (all functions are measurable by finite step counts on bounded ranges and the smooth approximations) now gives
\[
 \int_J\A(e^y)dy\ll(\log V)^C.
\]

For integers $X<N\le2X$, set $y_N=\tfrac12\log N$ and use the cells $[y_N,y_{N+1})$. Their lengths are comparable to $X^{-1}$. For $y$ in such a cell and any $0\le u\le a$, all three endpoints $e^y,e^{y-u},e^{y+u}$ move from their values at $y_N$ by $O(X^{-1/2})$. The exact prime-count formula for $F$ therefore differs by $O(1)$ uniformly in $u$, including strict endpoints. If two functions differ uniformly by at most $c$, their future maxima differ by at most $c$, and their reflected maxima by at most $2c$. It follows that $|\A(e^y)-\A(\sqrt N)|=O(1)$ uniformly on each cell. Summing the cell integrals in a fixed enlargement of the center interval yields
\[
 X^{-1}\sum_{X<N\le2X}\A(\sqrt N)\ll (\log X)^C.
\]
Theorem~\ref{thm:hall}, with $N\asymp X$, gives the asserted mean deficit. Markov's inequality on dyadic blocks gives the stated density-one upper bound.
\end{proof}
\begin{corollary}[Quantitative exceptional sets]\label{cor:density}
Assume RH. There is a constant $C$ such that, for every fixed $\eps>0$,
\[
 \#\{X<N\le2X:\Delta(N)>N^{1+\eps}\}\ll X^{1-\eps}(\log X)^C.
\]
In addition,
\[
 \#\{X<N\le2X:\Delta(N)>N(\log N)^{C+2}\}\ll X(\log X)^{-2}.
\]
The set $\mathcal S=\{N\ge3:\Delta(N)\le N(\log N)^{C+2}\}$ has natural density one, and $\Delta(N)=N^{1+o(1)}$ as $N\to\infty$ through $\mathcal S$.
\end{corollary}
\begin{proof}
Apply Markov's inequality to Theorem~\ref{thm:mean}, using $N\asymp X$ on the block. Summing the second bound over dyadic blocks (and treating any fixed initial segment separately) gives $o(X)$ exceptions up to $X$. The lower bound $\Delta(N)\ge\sum_{p\le\sqrt N}p\gg N/\log N$ from \eqref{eq:account} and the prime number theorem gives the exponent statement on $\mathcal S$. No intersection of countably many possibly different density-one sets is needed.
\end{proof}
\begin{corollary}[Weighted mean bound]
On RH, for any fixed $\nu>0$,
\[
 \frac1X\sum_{X<N\le2X}\Delta_\nu(N)
 \ll_\nu (X^\nu+X^{(\nu+1)/2})(\log X)^C.
\]
\end{corollary}
\begin{proof}
The proof of Theorem~\ref{thm:mean} gives a polylogarithmic mean for $\mathcal A(\sqrt N)$. Apply the weighted formula in Theorem~\ref{thm:hall}.
\end{proof}
\begin{theorem}[Near-extremal excursion concentration]\label{thm:concentration}
Assume RH. If $\A(x)\ge x^{1/4-\eta+\eps}$ for fixed $0<\eta<1/4$ and $\eps>0$, some positive excursion $J_j$ contains, inside $[0,x^{-1/4+\eta}]$, a measurable set of length $\gg x^{-1/4-3\eta+2\eps}(\log x)^{-C}$ on which $M_x>x^{1/2-2\eta}$. The number of excursions reaching this height is $O(x^{4\eta}(\log x)^C)$.
\end{theorem}
\begin{proof}
Put $W=x^{-1/4+\eta}$ and $A_*=x^{1/2-2\eta}$. The bound \eqref{eq:outer} gives an area of $O(x^{1/4-\eta}(\log x)^C)$ beyond $W$. The area below height $A_*$ in $[0,W]$ is at most $WA_*$. If $m_j$ is the length of the high part of the $j$th excursion in $[0,W]$, then $\sum_jA_jm_j\gg x^{1/4-\eta+\eps}$. By \eqref{eq:heights},
\[
 \sum_jm_j^2\gg x^{-1/2-2\eta+2\eps}(\log x)^{-C}.
\] Since $\sum_jm_j\le W$, the claimed maximum follows. The count of tall excursions follows from the same height budget.
\end{proof}
\begin{corollary}
Assume RH and suppose that, for some fixed $0<\eta<1/4$ and every $\eps>0$,
\[
 \sup_j\big|\{u\in J_j\cap[0,x^{-1/4+\eta}]:M_x(u)>x^{1/2-2\eta}\}\big|
 \ll_{\eta,\eps}x^{-1/4-3\eta+\eps}.
\]
Then
\[
 \D_1(N)\ll_\eps N^{9/8-\eta/2+\eps}.
\]
This additional hypothesis is not proved here.
\end{corollary}
\begin{proof}
Fix $\eps>0$. If $\A(x)\ge x^{1/4-\eta+\eps}$ for arbitrarily large $x$, Theorem~\ref{thm:concentration} gives a high-part length $\gg x^{-1/4-3\eta+2\eps}(\log x)^{-C}$, contradicting the displayed hypothesis with exponent $\eps$. Therefore $\A(x)\ll_{\eta,\eps}x^{1/4-\eta+\eps}$ for every $\eps>0$. Apply Theorem~\ref{thm:hall} at $x=\sqrt N$ and absorb its logarithmic error, using $\eta<1/4$. The length in these statements is measure, not necessarily the length of a contiguous high plateau.
\end{proof}

\section{From power savings to zeros}\label{sec:reverse}
\begin{theorem}[Zero-boundary equivalence]\label{thm:main}
For every fixed $\nu>0$, with the notation of Section~1,
\[
 \alpha_\nu<\nu+\tfrac12\quad\Longleftrightarrow\quad\Theta<1\quad\Longleftrightarrow\quad\Theta_\infty<1.
\]
Moreover $\alpha_1\le3(1+\Theta_\infty)/4$, and for absolute constants $c,C>0$,
\[
 c(1-\Theta_\infty)\le\tfrac32-\alpha_1\le C(1-\Theta_\infty).
\]
\end{theorem}
We first prove the nontrivial converse. Suppose $\D_\nu(N)\ll N^{\nu+1/2-\delta}$ for a fixed $\delta>0$. For $x=\sqrt N$ and $0<h\le\log2$ let
\[
 B=(2\pi(x)-\pi(xe^{-h})-\pi(xe^h))_+.
\]
A nonexceptional small prime $p\in(xe^{-h},x]$ must be used in $p^2$ or $pq$ with $x<q\le xe^h$, for sufficiently large $x$ (since $p\ge x/2$, both $p^3$ and $p^2q$ exceed $N$). The excess of the demand count $\pi(x)-\pi(xe^{-h})$ over the supply count $\pi(xe^h)-\pi(x)$ is $B$ when positive. There are at most $2m$ exceptional primes, and distinct regular composites cannot reuse a large prime. Thus at least $(B-2m)_+$ nonexceptional primes are forced to use a square. If $m\ge B/4$, then $\D_\nu\ge N^\nu B/4\gg x^{2\nu-1}B^2$. Otherwise at least $B/2$ squares are forced; their distinct integer distances from $x$ have sum at least $k(k-1)/2$ for $k$ such squares. By the mean value theorem $N^\nu-p^{2\nu}\gg_\nu x^{2\nu-1}(x-p)$. Thus in both cases
\begin{equation}\label{eq:midpoint}
 B\ll_\nu 1+x^{(1-2\nu)/2}\D_\nu^{1/2}\ll 1+x^{1-\delta}.
\end{equation}
For real $x$ replace it by the square root of the nearest integer to $x^2$. All three prime-count endpoints move by $O(x^{-1})$, so the counts change by $O(1)$. Hence $A(y)=\pi(e^y)$ satisfies
\[
 A(y)\le\tfrac12(A(y-h)+A(y+h))+O(e^{(1-\lambda_0)y}),\qquad
 \lambda_0=\min(\delta,1/4)>0.
\]
\begin{lemma}[Long twisted sums]\label{lem:twist}
Under this midpoint estimate, there is $L\ll1/\lambda_0$, absolute up to the chosen exponent, such that for $T\ge2$, $X\ge T^L$, and any $X\le a<b\le2X$,
\begin{equation}\label{eq:twist}
 \left|\sum_{a<n\le b}\Lambda(n)n^{-iT}\right|\ll X\log X/T.
\end{equation}
\end{lemma}
\begin{proof}
Take a log interval $I$ containing $[\log X,\log(2X)]$ with fixed positive margins and length at most $2\log2$. The midpoint error on $I$ is at most $E_0=C X^{1-\lambda_0}$. For any chord $l$ through the endpoint values on a subinterval $[c,d]\subset I$, put $R=\sup_{[c,d]}(A-l)$. This is finite. Every interior point $y$ is a midpoint of one endpoint and another point in $[c,d]$ (choose the left endpoint for $y\le(c+d)/2$ and the right otherwise). The midpoint error bound applies, so $A(y)-l(y)\le R/2+E_0$. At the endpoints the difference is zero. Taking the supremum yields $R\le2E_0$.

Define the lower convex envelope $g(y)$ as the infimum of $\sum_j t_j A(y_j)$ over all finite convex combinations $t_j\ge0$, $\sum_j t_j=1$, $\sum_j t_jy_j=y$, with $y_j\in I$. For any fixed finite support the minimum of this linear objective under the two equality constraints occurs at an extreme point with at most two nonzero coefficients. The chord inequality therefore gives $A(y)-2E_0\le g(y)\le A(y)$ without any continuity assumption on $A$. The envelope is convex by combining finite combinations; it is bounded by $O(X)$. On the interior interval $[\log X,\log(2X)]$ its one-sided derivatives are bounded by $O(X)$ via the fixed margins, are monotone, and have total variation $O(X)$. In particular $g$ is locally absolutely continuous.

For $X\le a<b\le2X$, decompose the Stieltjes integral of $dA$ as that of $dg$ and $d(A-g)$. Integration by parts for the bounded monotone derivative of $g$ gives an $O(X/T)$ bound for the first term. For the second term, $A-g$ is right-continuous of bounded variation, with supremum at most $2E_0$, so Stieltjes integration by parts on $(\log a,\log b]$ gives
\[
 \left|\int_{(\log a,\log b]}e^{-iTy}\,d(A-g)(y)\right|\ll(1+T)E_0.
\]
Consequently the twisted prime sum is $\ll X/T+(1+T)E_0$. Partial summation multiplies this bound by $O(\log X)$ to insert $\log p$, uniformly over all subintervals. The higher prime powers contribute $O(\sqrt X(\log X)^2)$. Taking $L=\lceil2/\lambda_0\rceil+3$ ensures, for $X\ge T^L$ and $T\ge2$, that $TX^{1-\lambda_0}\log X$ and $\sqrt X(\log X)^2$ are absorbed by $X\log X/T$. This proves \eqref{eq:twist} with an absolute choice $L\ll1/\lambda_0$; implicit constants may depend on the constant in the midpoint estimate.
\end{proof}

\begin{lemma}[High-order detection]\label{lem:detection}
Suppose \eqref{eq:twist} holds with fixed $L\ge3$. Then $\Theta_\infty\le1-r$ for some $r\gg1/L$, with an absolute implied constant.
\end{lemma}
\begin{proof}
Suppose instead that $\rho_0=\beta+iT$ with $\beta\ge1-r$, $T$ arbitrarily large, where $r$ will be chosen below independently of $T$. At $s_0=1+r+iT$ the real part of the classical Hadamard logarithmic derivative formula \cite{mv} gives
\[
 \sum_\rho\Re\frac1{s_0-\rho}=\Re\frac{\zeta'}{\zeta}(s_0)+\tfrac12\log T+O(1).
\]
Since $|\zeta'/\zeta(s_0)|\ll1/r$ and each real part is at least $r/|s_0-\rho|^2$, we obtain
\begin{equation}\label{eq:localzeros}
 \sum_\rho\frac{r^2}{|s_0-\rho|^2}\le C_1(r\log T+1).
\end{equation}
For $T\ge\exp(1/r)$ the disk $|s_0-\rho|\le8r$ contains at most $n\le C_2r\log T$ zeros with multiplicity, with an absolute $C_2$. It contains $\rho_0$, so among $z_j=r/(s_0-\rho_j)$ in this disk some has modulus at least $1/2$.
Choose a sufficiently large absolute $K_0$ and let $K=\max(K_0,100eL)$. Put $M=\lfloor Kr\log T\rfloor$. The Kolesnik--Straus power-sum theorem, in the form \cite[Theorem 5.2]{tz}, supplies $M+1\le m\le M+n$ with
\[
 \left|\sum_{j=1}^n z_j^m\right|
 \ge1.007\left(\frac{n}{4e(M+n)}\right)^n(1/2)^m\ge3^{-m}.
\]
For the last inequality, order the local $z_j$ by nonincreasing modulus before applying the power-sum theorem. For $m>M$ one has $m>Kr\log T$. The function $t\log(4e(1+M/t))$ is increasing for $t>0$, since its derivative is $\log(4e(1+M/t))-M/(M+t)>0$. Thus
\[
 \frac{n}{m}\log\frac{4e(M+n)}{n}\le\frac{C_2}{K}\log(4e(1+K/C_2)).
\]
Choose the absolute $K_0$ sufficiently large that the right side is less than $\log(3/2)$ for all $K\ge K_0$. This proves the stated bound uniformly in the number of local zeros. The remaining zeros contribute at most $C_1(r\log T+1)8^{2-m}=o(3^{-m})$ by \eqref{eq:localzeros}. Differentiating the meromorphic logarithmic derivative $m-1$ times, the pole at $1$ and the trivial zeros contribute $o(3^{-m})$ after scaling by $r^m/(m-1)!$ (their distances are at least $T$, and their summed inverse $m$th powers are $O(T^{1-m})$). The constant in the canonical product disappears after differentiation. The Euler series at $s_0$ therefore satisfies
\begin{equation}\label{eq:detector}
 \left|\frac{r^m}{(m-1)!}\sum_{n\ge2}\frac{\Lambda(n)(\log n)^{m-1}}{n^{1+r+iT}}\right|\ge\tfrac12\,3^{-m}.
\end{equation}
Set $k=m-1$ and $X_0=T^L$. For $n\le X_0$, Chebyshev's bound and $k!\ge(k/e)^k$ show that the normalized sum has modulus at most
\[
 O\left(r L\log T\left(\frac{erL\log T}{k}\right)^k\right)=o(3^{-m}),
\]
since $k\ge\lfloor Kr\log T\rfloor$ and $K\ge100eL$.
For $t\ge X_0$, summing \eqref{eq:twist} over consecutive dyadic blocks starting at $X_0$ and the last partial block gives
\[
 S(t):=\sum_{X_0<n\le t}\Lambda(n)n^{-iT}\ll t\log t/T.
\]
Use a single global partial summation with $w(t)=t^{-1-r}(\log t)^k$. The boundary at $X_0$ is zero, and $S(t)w(t)\to0$ as $t\to\infty$ for each fixed $T,r,k$. Since
\[
 |w'(t)|\le t^{-2-r}\big(k(\log t)^{k-1}+(1+r)(\log t)^k\big),
\]
the absolute normalized long contribution is at most
\begin{align*}
 &\ll \frac{r^{k+1}}{k!T}\int_1^\infty t^{-1-r}
    \big(k(\log t)^k+(1+r)(\log t)^{k+1}\big)\,dt\\
 &=\frac{O(1)}{T}\left(k+\frac{(1+r)(k+1)}r\right)
 =O_{r,K}(\log T/T).
\end{align*}
Here the integral evaluation uses $\int_1^\infty t^{-1-r}(\log t)^jdt=j!/r^{j+1}$. The implicit constant in the long-sum estimate may depend on the assumed constant in \eqref{eq:twist}; this affects only how large $T$ must be.
Now choose $r=\min(1/100,1/(4(K+C_2+1)\log3))$. For sufficiently large $T$, $m\log3\le(\log T)/4$. Both short and long sums contradict \eqref{eq:detector}. The chosen $r$ is bounded below by a positive absolute constant times $1/L$. This proves the lemma.
\end{proof}

\section{Completion of the equivalence and quantitative bounds}
Lemmas \ref{lem:twist} and \ref{lem:detection} prove $\Theta_\infty<1$ under any fixed power saving. They give quantitatively $1-\Theta_\infty\gg\min(\delta,1/4)$. The order of choices is essential: first $\delta,\lambda_0,L$, then $K$, then fixed $r$, and finally arbitrarily large $T$. No zero simplicity or lower bound for individual zero spacing is assumed.

Conversely, if $\Theta_\infty<1$ take $\theta\in(\Theta_\infty,1)$, with $\theta\ge1/2$. Lemmas \ref{lem:area}, \ref{lem:tail}, and \ref{lem:upper} give
\begin{equation}\label{eq:uppergeneral}
 \D_\nu(N)\ll_{\nu,\theta,\mathcal Z_\theta} N^\nu x^{(3\theta-1)/2}(\log x)^C+W_\nu(N).
\end{equation}
Indeed $(4\theta-2)/(1+\theta)\le(3\theta-1)/2$ and $2\theta-1\le(3\theta-1)/2$. All exponents in \eqref{eq:uppergeneral} are strictly below $\nu+1/2$ for fixed $\nu>0$: the transport saves $3(1-\theta)/4$, and the prime-factor term saves $\nu/2$ when $0<\nu<1$ or $1/2$ in exponent when $\nu\ge1$ (with a logarithmic loss at $\nu=1$). For $\nu=1$, first fixing each $\theta>\Theta_\infty$ and taking the limsup in $N$, then letting $\theta\downarrow\Theta_\infty$, yields $\alpha_1\le3(1+\Theta_\infty)/4$; if $\Theta_\infty=1$ this follows from the trivial bound. The functional equation and infinitely many zeros give $\Theta_\infty\ge1/2$. The prime number theorem excludes zeros on $\Re s=1$, and bounded-height compact regions contain finitely many nontrivial zeros. Hence $\Theta_\infty<1$ is equivalent to $\Theta<1$.

By \eqref{eq:account} and the prime number theorem, $1\le\alpha_1\le3/2$. If $s=3/2-\alpha_1>0$, take $\delta=s/2$ in the converse; then $1-\Theta_\infty\gg s$. The forward bound gives $s\ge3(1-\Theta_\infty)/4$. This proves Theorem \ref{thm:main}, including the case $s=0$.

\begin{corollary}
On RH, $\D_1(N)\ll N^{9/8}(\log N)^C$. A positive answer to the first question of Erd\H{o}s \#879 would imply a fixed-width zero-free strip for $\zeta$.
\end{corollary}
\begin{remark}
The last consequence uses only the weak fact that a near-linear error has a fixed power saving below $N^{3/2}$. It does not assert RH, a fixed-width zero-free strip unconditionally, or the full near-linear conjecture. The exact value of $\Theta$ is not required to equal $\Theta_\infty$.
\end{remark}

\begin{corollary}[Prime-counting formulation]\label{cor:pnt}
The conditions in Theorem~\ref{thm:main} are also equivalent to the existence of a fixed $\lambda>0$ such that
\[
 \pi(t)-\Li(t)=O(t^{1-\lambda})\qquad(t\to\infty).
\]
\end{corollary}
\begin{proof}
A fixed-width zero-free strip allows a choice $\Theta\le\theta<1$, $\theta\ge1/2$, with no exceptional zeros. Then $P_\theta(t)=\int_2^t dv/\log v$, differing from the usual logarithmic integral by at most a constant. Lemma~\ref{lem:increment} gives the estimate after slightly reducing the saving to absorb logarithms. Conversely, partial summation and the bound for prime powers imply $\psi(t)=t+O(t^{1-\lambda'})$ for a fixed $0<\lambda'<\min(\lambda,1/2)$. For $\Re s>1$, the identity
\[
 -\frac{\zeta'}{\zeta}(s)=s\int_1^\infty\psi(t)t^{-s-1}\,dt
 =\frac{s}{s-1}+s\int_1^\infty(\psi(t)-t)t^{-s-1}\,dt
\]
extends meromorphically to $\Re s>1-\lambda'$ with no pole there except $1$. Thus there are no zeta zeros in that half-plane. This last prime-counting equivalence is classical; the new link studied here is the implication from the coprime extremal problem.
\end{proof}

\section{Average versions of fixed power savings}
For completeness, put $J_\nu(N)=G_\nu(N)-\sum_{p\le N}p^\nu$. It is nondecreasing: an optimal set at an earlier integer may be enlarged by all newly available primes, which are coprime to every earlier selected element.

\paragraph{One-sided persistence.} For $N/2\le M\le N$, monotonicity and the identity $\Delta_\nu(N)=1+N^\nu\pi(\sqrt N)-J_\nu(N)$ give
\[
 \D_\nu(M)\ge\D_\nu(N)-C_\nu\big((N-M)N^{\nu-1/2}+N^\nu\big).
\]
Indeed, $\pi(\sqrt N)-\pi(\sqrt M)\le\sqrt N-\sqrt M+1$, and $|N^\nu-M^\nu|\ll_\nu(N-M)N^{\nu-1}$ on this range. Multiplying by the appropriate factors and using $\pi(\sqrt M)\le\sqrt N$ proves the bound. This does not require monotonicity of the deficit itself.

For fixed $r_0>0$, suppose there is a fixed $\delta>0$ such that for every sufficiently large dyadic block (or every sufficiently large $X$),
\[
 X^{-1}\sum_{X<N\le2X}\D_\nu(N)^{r_0}\ll X^{r_0(\nu+1/2-\delta)}.
\]
Write $D=\D_\nu(N)$. If $D\le4C_\nu N^\nu$, the desired $O(N^\nu)$ term covers it. Otherwise take $h=\lfloor c_\nu DN^{1/2-\nu}\rfloor$ with $c_\nu>0$ sufficiently small. Since $D\le N^\nu\pi(\sqrt N)\le N^{\nu+1/2}$, one has $h\le N/2$. For all $M\in[N-h,N]$ the persistence estimate implies $\D_\nu(M)\ge D/2$, and $h+1\gg_\nu DN^{1/2-\nu}$. The interval is covered by at most two adjacent dyadic blocks at scale comparable to $N$. Hence
\[
 D^{r_0+1}N^{1/2-\nu}\ll_{\nu,r_0} \sum_{N-h\le M\le N}\D_\nu(M)^{r_0}
 \ll N^{1+r_0(\nu+1/2-\delta)}.
\]
Taking the $(r_0+1)$-st root and restoring the small-deficit case yields
\[
 \D_\nu(N)\ll N^\nu+N^{\nu+1/2-r_0\delta/(r_0+1)}.
\]
This is a fixed power saving and the proof works also for $0<r_0<1$, without a convexity inequality for moments. Conversely a uniform power saving implies a power saving in every fixed positive moment by direct summation. By Theorem~\ref{thm:main}, for each fixed $\nu,r_0>0$, existence of a fixed positive saving in that moment is equivalent to $\Theta<1$.

\section{A limitation of the available budgets}
\begin{proposition}[Deletion model]\label{prop:model}
Assume RH. There exists a subset $\Pp^*\subset\Pp$ preserving the RH-type pointwise counting error (up to fixed log powers), local increment second moment, disjoint-interval budget, and square-gap bound, for which the critical Hall area is $\gg x^{1/4}$ on a sequence of centers. The model also preserves upper bounds for fixed prime-tuple counts with nonnegative weights, by restriction of the counted tuples.
\end{proposition}
\begin{proof}
Choose sufficiently large integers $X_j\to\infty$ with $X_{j+1}\ge X_j^4$, and put $\tau_j=X_j^{-1/4}$. In the interval $[X_je^{\tau_j/2},X_je^{3\tau_j/4}]$ remove $B_j=\lfloor\sqrt{X_j}(\log X_j)^4\rfloor$ primes, no two adjacent in the original prime sequence. Under RH, $\pi(t)=\Li(t)+O(\sqrt t(\log t)^2)$, so this interval has $\asymp X_j^{3/4}/\log X_j$ primes. Since $B_j=o(X_j^{3/4}/\log X_j)$, one can choose the deletions nonconsecutively (for instance from alternate positions). The blocks can be chosen separated by retained primes. The rapid growth ensures the cumulative deletion count $D(t)$ satisfies $D(t)\ll\sqrt t(\log t)^4$: the sum of block sizes up to the most recent block that begins before $t$ is dominated by its size. Hence $\pi^*(t)=\pi(t)-D(t)$ has the asserted pointwise error.

Every gap of the retained sequence consists of one or two old gaps, and these old gaps are not reused. If its left endpoint is $\le Y$, each of the at most two old gaps starts at a prime $\le2Y$ by Bertrand's postulate. By $(g_1+g_2)^2\le2(g_1^2+g_2^2)$ the new square moment satisfies $\mathcal G^*(Y)\le2\mathcal G(2Y)\ll Y(\log Y)^3$ on RH, including the gap that crosses the truncation point.

For the cumulative deletion count $D_j(v)$ of the $j$-th block in log coordinates, monotonicity gives $0\le D_j(v+h)-D_j(v)\le B_j$. Each deleted prime contributes to this increment on a log interval of length $h$, so
\[
 \int_{\R}(D_j(v+h)-D_j(v))\,dv=h B_j,
 \qquad \int_{\R}|D_j(v+h)-D_j(v)|^2dv\le hB_j^2.
\]
Likewise on any internally disjoint family of half-open intervals the deletion increments are nonnegative and sum to at most $B_j$, hence their squared sum is at most $B_j^2$. For a fixed bounded log block and increments $0<h\le1$, only deletion blocks meeting its fixed enlargement can change its counts. At sufficiently large scales at most one such block is present, and its center is comparable to the physical scale $V$ of the log block. Consequently $B_j^2\ll V(\log V)^8$ there. These bounds together with the original RH-type estimates prove the required local increment and disjoint-interval budgets for $\pi^*$, including strict endpoints as in Lemma~\ref{lem:variation}. For any fixed nonnegative tuple-counting weight, the summation domain after deletion is a subset of the original domain, so any upper bound for that count is inherited.

At center $x=X_j$, choose the witness endpoint $v=\tau_j$ for each $0\le u\le\tau_j/4$. The interval $(xe^u,xe^v]$ on the supply side contains the entire deleted block, while the mirrored demand side contains no deletion. No other deletion block intersects either side for large $j$. Thus $F^*(v)-F^*(u)=F(v)-F(u)+B_j$. The original imbalance is bounded in absolute value by $O(\sqrt x(\log x)^2)$, using the RH counting error and smooth drift $O(x\tau_j^2/\log x)$. The deletion dominates it. Therefore $M_x^*(u)\gg\sqrt x(\log x)^4$ throughout $[0,\tau_j/4]$. Integration gives $\A^*(x)\gg x^{1/4}(\log x)^4$ along the chosen centers.
\end{proof}
The model is not the full prime sequence. It is a limitation of deductions from the listed inputs (with the stated allowance for fixed logarithmic losses), not a counterexample to RH or Problem 879. It shows that a single persistent excursion may exhaust the shared error budget. No assertion is made that the deletion preserves the Euler product, tuple asymptotics or lower bounds, or statistics with weights or normalizations that themselves change with the sequence.

\section{Context, dependencies, and limitations}
Erd\H{o}s reports the Erd\H{o}s--van Lint asymptotic, the divergence of the normalized deficit, and a conditional near-linear estimate on p.~120 of \cite{erdos}. That page refers to Problem 623, \emph{Nieuw Archief voor Wiskunde} (1983), p.~81. The related later collection \cite{erdos1998} is listed for bibliographical context. We have not independently inspected the text of the original 1983 problem or the 1998 chapter; no mathematical or priority claim is based on either. The online record \cite{bloom} formulates the uniform near-linear question. We do not interpret the abbreviated historical exponent in \cite{erdos} as a verified fixed positive power saving without checking the underlying proof and its quantifiers. The endpoint comparison in Section~1 is independent of that issue. A full historical priority review remains necessary.

The explicit formula, power-sum theorem, reflection principle and published prime-gap moment estimates are classical or previously published tools. The results here concern their relationship with the coprime extremal objective, in particular the zero-boundary equivalence, the Hall and queue area formulas, and the independent-row gap correspondence. We make no claim to priority for the general matching idea.

All RH-dependent statements are formulated as implications with RH as a hypothesis; no other proof or claimed proof of RH is an input. The first question of Problem 879 asks for a uniform near-linear bound, which is not proved here. The density-one result cannot be promoted to that assertion, nor does the equivalence with a fixed-width zero-free strip establish a converse to the full RH. No structural classification or exact factorization algorithm for optimal sets is needed. The additional high-part length hypothesis in the corollary after Theorem~\ref{thm:concentration} remains unproved. The deletion model concerns only the specified statistical inputs and cannot be applied as a counterexample for the actual primes.

\end{document}